\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=27.5mm,right=27.5mm,top=27mm,bottom=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The minimum degree of minimally k-extendable graphs of order at most 4k}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\odd}{odd}
\hypersetup{pdfauthor={Tianhong Kan, Hongliang Lu, Yuan Yuan}}
\ifdefined\XeTeXversion
  \IfFileExists{texgyretermes-regular.otf}
    {="[texgyretermes-regular.otf]" at 13bp
     ="[texgyretermes-regular.otf]" at 8.7bp}
    {="Liberation Serif" at 13bp
     ="Liberation Serif" at 8.7bp}
\else
  \def\NameFont{\fontsize{13bp}{15bp}\selectfont}
  \def\NoteFont{\fontsize{8.7bp}{11bp}\selectfont}
\fi
\newcommand{\AuthorMark}[1]{\textsuperscript{\normalfont\scriptsize #1}}
\newcommand{\Affiliation}[2]{\nointerlineskip\vbox to 11bp{\vss\hbox to \textwidth{%
  \hskip 5bp\makebox[7bp][l]{\raisebox{3bp}{\normalfont\scriptsize #1}}\NoteFont #2\hfil}\kern0pt}}
\newcommand{\AuthorNotes}{%
  \Affiliation{1}{School of Mathematics and Statistics, Xi’an Jiaotong University, Xi’an, China (kantianhong@outlook.com).}%
  \Affiliation{2}{School of Mathematics and Statistics, Xi’an Jiaotong University, Xi’an, China (luhongliang215@sina.com).}%
  \Affiliation{3}{School of Mathematics and Statistics, Hainan University (yyuan@hainanu.edu.cn).}}
\makeatletter
\let\OriginalTitle\@settitle
\renewcommand{\@settitle}{\vspace*{-50.035bp}\OriginalTitle}
\renewcommand{\@setauthors}{%
  \vbox to 17.45bp{\vskip 13.9bp
    \hbox to \textwidth{\hfil\NameFont\authors\hfil}\vss}}
\let\OriginalKeywords\@setkeywords
\renewcommand{\@setkeywords}{\OriginalKeywords\par
  \nointerlineskip\vbox to 21.2bp{\baselineskip=11bp\relax
    \vskip -0.32bp\AuthorNotes\vss}}
\makeatother
\begin{document}
\author[]{Tianhong Kan\AuthorMark{1}\hspace{25bp}Hongliang Lu\AuthorMark{2}\hspace{25bp}Yuan Yuan\AuthorMark{3}}
\title[Minimum degree and matching extension]{The minimum degree of minimally $k$-extendable graphs of order at most $4k$}
\begin{abstract}
Lou and Yu conjectured that a minimally $k$-extendable graph on at most $4k$
vertices has minimum degree $k+1$, $2k$ or $2k+1$. We prove both of their minimum-degree
conjectures. In the nonbipartite case the minimum degree is $2k+1$ below order $4k$ and is
either $2k$ or $2k+1$ at order $4k$. For any $k$-extendable graph of order $4k$ and minimum degree
at least $2k+1$, we show that every $2k$-set inducing a graph without a perfect matching is
the union of two factor-critical components. Replacing any one vertex of such a set by any
outside vertex gives a set with a perfect matching. We use this exchange property to localize
the obstructions to matching extension at a minimum vertex cut.
\end{abstract}
\maketitle
\vspace{-15bp}

\section{Introduction}

A matching of size $k$ in a graph $G$ extends to a perfect matching precisely when the
vertices it leaves uncovered induce a graph with a perfect matching. Following Plummer \cite{ref6},
a connected graph of order at least $2k+2$ is $k$-extendable if it contains a matching of size
$k$ and every such matching extends to a perfect matching. It is minimally $k$-extendable if
deleting any edge destroys $k$-extendability. All graphs are finite, simple and undirected.

Plummer \cite{ref6} proved that $k$-extendability implies $(k+1)$-connectivity. For minimally $k$-extendable bipartite graphs, Lou \cite{ref2} proved that at least $2k+2$ vertices have degree $k+1$.
For a nonbipartite $k$-extendable graph of order $n\le 4k$, Lou and Yu \cite[Theorem 7]{ref3} obtained
the stronger bound $\kappa (G)\ge 2k$. Their first conjecture restricts $\delta (G)$ to $\{k+1,2k,2k+1\}$
for all minimally $k$-extendable graphs with $n\le 4k$. Their second predicts $\delta (G)=2k+1$ if
$n\le 4k-2$ and $\delta (G)\ge 2k+1$. Gan and Huang \cite{ref1} proved the conjecture for $k=2,3$. The
following theorem settles Conjectures 1 and 2 of Lou and Yu \cite{ref3}.

\begin{theorem}\label{th:1.1}
Let $G$ be a minimally $k$-extendable graph on $n$ vertices, where $k\ge 1$ and
$2k+2\le n\le 4k$. Then
\begin{enumerate}
\item if $G$ is bipartite, then $\delta (G)=k+1$,
\item if $G$ is nonbipartite and $n<4k$, then $\delta (G)=2k+1$,
\item if $G$ is nonbipartite and $n=4k$, then $\delta (G)\in \{2k,2k+1\}$.
\end{enumerate}
\end{theorem}

All three values occur in the stated range. At order $2k+2$ the graphs $K_{k+1,k+1}$ and $K_{2k+2}$
give $k+1$ and $2k+1$, respectively. In either graph the endpoints of any deleted edge can
be left uncovered by a matching of size $k$. For $k\ge 2$, two disjoint copies of $K_{2k}$ joined by a
perfect matching give the nonbipartite example of degree $2k$ at order $4k$ \cite[Proposition 6.1]{ref1}.

\smallskip\noindent\textbf{Reduction.} A graph is $\ell$-factor-critical if deleting any $\ell$ vertices leaves a graph with a perfect
matching. For $\ell =1$ we say factor-critical. By the results above it remains to prove the upper
bound in the nonbipartite case and to rule out $2k$ when $n<4k$. Set $m=2k$. If $n<2m$,
then $n\le 2m-2$ by parity. Thus $k\ge (n+2)/4$, so $G$ is $m$-factor-critical by Zhang, Wang
and Lou \cite{ref9}. This implies $\delta (G)\ge m+1$, since otherwise one could delete an $m$-set containing
all neighbours of a vertex but avoiding the vertex itself.

For the remainder of the proof, let $G$ be a nonbipartite graph as in Theorem~\ref{th:1.1} and
suppose, towards a contradiction, that
\begin{equation}\label{eq:1.1}
  \delta(G)\ge m+2,\qquad \kappa(G)\ge m,\qquad m+2\le n\le 2m.
\end{equation}
Only the degree bound is an additional assumption. If $G$ is $m$-factor-critical, it is minimally
so. Indeed, $G-e$ is connected and contains a $k$-matching for each $e$, so $m$-factor-criticality
of $G-e$ would imply $k$-extendability. In this case the desired upper bound also follows from
the result stated in Lu, Luo and Ma \cite[Theorem 1.1]{ref5}. The case in which $G$ fails to be
$m$-factor-critical requires a separate argument at order $4k$.

\smallskip\noindent\textbf{Proof strategy.} An edge whose deletion prevents a matching from extending gives a separator
with many odd components. A comparison lemma of Lu, Luo and Ma \cite{ref5} rules out cycles of
edges with suitably related separators. When $\kappa (G)=m$, we work in a smallest component
$F$ cut off by an $m$-cut $T$. Some edges inside $F$ may escape the comparison. We show
that these edges are critical for factor-criticality inside $F$. This forces two vertices of small
degree in $G[F]$. The edges from these vertices to $T$ supply a $4$-cycle to which the comparison
does apply. The proof includes the comparison argument and does not depend on a general
minimum-degree theorem for minimally factor-critical graphs.

An $m$-cut is a set of $m$ vertices whose deletion disconnects the graph. We identify a
component with its vertex set. Write $\odd(L)$ for the number of odd components of $L$, $N_L(U)$
for the external neighbourhood of $U$, and $e_L(U,W)$ for the number of edges between disjoint
sets. The empty graph has a perfect matching.

\section{Matchable sets and edge deletion}

Call an $m$-set $S$ matchable if $G[S]$ has a perfect matching, and exceptional otherwise. If
$S$ is matchable, $G-S$ has a perfect matching by $k$-extendability. At order $2m$ the converse
also holds. For $n=2m$ and $\delta (G)\ge m+1$, the argument of Zhang, Lou and Zhang \cite{ref8} gives
a partition into two pairs of factor-critical components whenever $G$ is not $m$-factor-critical.
We need the structure for every exceptional set.

\begin{lemma}\label{th:2.1}
Let $G$ be any $k$-extendable graph of order $n$ with $m=2k$, $m+2\le n\le 2m$ and
$\delta (G)\ge m+1$. Exceptional sets can occur only when $n=2m$. For every exceptional set $A$,
each of $G[A]$ and $G-A$ has exactly two components, both factor-critical. For all $x\in A$ and
$y\notin A$, the set $(A\setminus \{x\})\cup \{y\}$ is matchable. Consequently every set of at least $m+1$ vertices
contains a matchable $m$-set.
\end{lemma}
\begin{proof}
Since $\delta (G)>n/2$, $G$ is nonbipartite, so $\kappa (G)\ge m$ by \cite[Theorem 7]{ref3}. If $n<2m$, then
$G$ is $m$-factor-critical by \cite{ref9}. Thus every set of $n-m$ vertices induces a graph with a perfect
matching. The same holds for every larger even order, by induction in steps of two. Indeed,
any such set contains an edge, and removing its ends permits induction. Since $m\ge n-m$,
there are no exceptional sets.

Let $n=2m$. First consider an exceptional set $A$ for which $\nu (G[A])=k-1$, where $\nu$
denotes the matching number. Write $B=V(G)\setminus A$. The set $B$ is exceptional as well. The
two vertices missed by a maximum matching of $G[A]$ are nonadjacent. Add an edge from one
of them to $B$, possible since $\delta (G)\ge m+1$, and extend the resulting $k$-matching. The perfect
matching uses exactly two edges between $A$ and $B$, so $\nu (G[B])=k-1$.

We adapt the Gallai--Edmonds argument of \cite{ref8}. For $I=A,B$, let $D_I$ consist of the
vertices exposed by at least one maximum matching of $G[I]$. Put $P_I=N_{G[I]}(D_I)$ and
$C_I=I\setminus (D_I\cup P_I)$. By the Gallai--Edmonds theorem \cite{ref4}, $G[D_I]$ has $|P_I|+2$ components,
each factor-critical, and every maximum matching of $G[I]$ matches $P_I$ into distinct such
components.

If $x\in D_A$ and $xy$ is an edge to $B$, use the preceding extension with a maximum matching
exposing $x$ and with the prescribed edge $xy$. The restriction of this perfect matching to $B$
is a maximum matching of $G[B]$ that exposes $y$. Thus no edge joins $D_A$ to $B\setminus D_B$, or,
symmetrically, $D_B$ to $A\setminus D_A$. When $A\setminus D_A\ne \emptyset$, the set $D_A\cup P_B$ separates $A\setminus D_A$ from
$D_B$. Hence $m-|D_A|\le |P_B|$, an inequality that also holds if $A=D_A$. By symmetry,
\[
  |P_A|\le m-|D_A|\le |P_B|\le m-|D_B|\le |P_A|.
\]
Equality gives $C_A=C_B=\emptyset$. An edge in $P_A$, together with a maximum matching of $G[B]$,
would extend to a perfect matching whose restriction to $A$ is a maximum matching containing
that edge. This contradicts the decomposition. Hence $P_A$ is independent, and any vertex of
$P_A$ has degree at most $|D_A|+|P_B|=m$. Since $\delta (G)>m$, we have $P_A=P_B=\emptyset$. This
proves the asserted structure in the case under consideration.

Each component of $G[A]$ has external neighbourhood $B$ by $m$-connectivity. After removing
$x$, match the remainder of its component internally. Match $y$ to a neighbour in the other
component, and match the remaining vertices there by factor-criticality. Thus every single
exchange from $A$ produces a matchable set.

Finally, start at any exceptional set and take a shortest sequence of single exchanges to
a matchable $m$-set. Such a sequence exists since $G$ contains a $k$-matching and any two $m$-sets are linked by single exchanges. The penultimate set has matching number $k-1$, since
removing a vertex destroys at most one matching edge. All its one-exchange neighbours are
matchable by the preceding argument. Hence the sequence has length one. This proves the
assertions for all exceptional sets. The final assertion follows by exchanging within the given
larger set if necessary.
\end{proof}

We use the following version of the minimum-witness argument of \cite[Lemma 2.1]{ref5}. Restricting the allowed vertex sets is essential at order $4k$.

\begin{lemma}\label{th:2.2}
Let $\mathcal A$ be a nonempty family of $\ell$-sets of a graph $L$ such that $L-S$ has a perfect
matching for every $S\in \mathcal A$. For each edge $e=uv$ for which $L-e-S$ has no perfect matching
for some $S\in \mathcal A$, choose a set $X_e$ of minimum cardinality satisfying
\begin{equation}\label{eq:2.1}
  X_e\supseteq S'\text{ for some }S'\in\mathcal A,\qquad \odd(L-e-X_e)>|X_e|-\ell.
\end{equation}
Write $X=X_e$ and $r=|X|-\ell$. Then $X$ avoids $u,v$, and $L-e-X$ has exactly $r+2$ odd
components, two of which contain $u$ and $v$ separately. For distinct incident edges $e,g$ with
such sets, $X_e\cap X_g$ contains no member of $\mathcal A$.

If $r>0$ and every $\ell$-subset of $X$ belongs to $\mathcal A$, then for the union $W$ of any $j\ge 1$ odd
components of $L-e-X$,
\begin{equation}\label{eq:2.2}
  |N_L(W)\cap X|\ge\ell+\min\{r,j\}.
\end{equation}
\end{lemma}
\begin{proof}
Tutte's theorem \cite{ref7} applied to $L-e-S$ gives a set as in \eqref{eq:2.1} by adjoining $S$ to a
violating set. Applying the same theorem to $L-S'$ gives $\odd(L-X)\le r$. Since $|V(L)|-\ell$
is even, parity gives
\[
  r+2\le\odd(L-e-X)\le\odd(L-X)+2\le r+2.
\]
Thus deleting $e$ splits an even component of $L-X$ into two odd components. If $S''\in \mathcal A$ is
contained in $X$, deleting $X\setminus S''$ from $L-e-S''$ leaves $r+2$ odd components. Every perfect
matching of $L-S''$ therefore uses $e$. Two incident edges cannot both be forced in this way
for the same $S''$.

If \eqref{eq:2.2} fails, restore $r-\min\{r,j\}+1$ vertices of $X$ with no neighbours in $W$. The remaining
set $X'$ has size $\ell +\min\{r,j\}-1\ge \ell$ and contains a member of $\mathcal A$. The $j$ chosen components
persist, so $\odd(L-e-X')\ge j>|X'|-\ell$, contrary to the choice of $X$.
\end{proof}

Apply Lemma~\ref{th:2.2} with $L=G$, $\ell =m$ and $\mathcal A$ the family of matchable $m$-sets. Every edge $e$
has such a set $X_e$, which we call a minimum witness. Indeed, $\kappa (G)\ge 2$ ensures that $G-e$ is
connected. It contains a $k$-matching since a perfect matching of $G$ loses at most one edge and
$n/2-1\ge k$. By minimality, some $k$-matching in $G-e$ fails to extend there. Its endpoints
form the required member of $\mathcal A$. Fix these witnesses throughout.

\smallskip\noindent\textbf{A forest criterion.} We state the comparison principle in a form that permits the deletion
of a whole part of a graph. In particular, marked components need not be odd. A proof is
included in Appendix A.

\begin{lemma}[{\cite[Lemmas 3.1, 3.2 and 3.4]{ref5}}]\label{th:2.3}
Let $H$ be $(\ell +1)$-connected, where $\ell \ge 1$, and let
$J$ be a subgraph all of whose vertices have degree at least $\ell +2$ in $H$. For every $e=uv\in E(J)$
let $Z_e\subseteq V(H)\setminus \{u,v\}$ and $\rho_e=|Z_e|-\ell \ge 0$. Mark $\rho_e+2$ components of $H-e-Z_e$,
including distinct components containing $u$ and $v$. Assume that the union of any $j\ge 1$
marked components has at least $\ell +\min\{\rho_e,j\}$ neighbours in $Z_e$. Assume also that for distinct
incident edges $e,g$ of $J$,
\begin{equation}\label{eq:2.3}
  |Z_e\cap Z_g|\le\ell-1\qquad\text{or}\qquad\min\{\rho_e,\rho_g\}=0.
\end{equation}
Then $J$ is a forest. If $H-e$ is not $(\ell +1)$-connected, the required choice for $e$ always exists
with $\rho_e=0$.
\end{lemma}

We record two applications. First, in a $2$-connected factor-critical graph $L$, the edges $e$
with both ends of degree at least three for which $L-e$ is not factor-critical form a forest.
Indeed, take $\ell =1$ and use the choice with $\rho_e=0$ whenever $L-e$ fails to be $2$-connected.
Otherwise use Lemma~\ref{th:2.2} with all singletons and mark the odd components. Here $r>0$
because deleting one vertex cannot disconnect $L-e$. The intersection condition for two
positive parameters follows from Lemma~\ref{th:2.2}.

Second, if $\kappa (G)\ge m+1$, there are no exceptional sets by Lemma~\ref{th:2.1}, since deleting one
would disconnect $G$. The same argument with $\ell =m$ and all $m$-sets applies to every edge
of $G$. For edges with $G-e$ still $(m+1)$-connected one has $|X_e|>m$, since $G-e-X_e$ is
disconnected. Lemma~\ref{th:2.3} would make $G$ a forest, contradicting \eqref{eq:1.1}. Thus $\kappa (G)=m$.

\section{A smallest component of a minimum cut}

Choose an $m$-cut $T$ and a component $F$ of $G-T$ so that $f=|F|$ is minimum over all
such pairs. Set $O=V(G)\setminus (F\cup T)$. Every component of $G-T$ has neighbourhood $T$, and
$|O|\ge f\ge 3$ by minimality and \eqref{eq:1.1}. Moreover,
\begin{equation}\label{eq:3.1}
  |N_G(P)|\ge m+1\qquad(\emptyset\ne P\subsetneq F).
\end{equation}
Indeed, $N_G(P)$ separates $P$ from $O$, and if $|N_G(P)|=m$, some component contained in $P$
would be smaller than $F$. Let $H$ be obtained from $G[F\cup T]$ by completing $T$ to a clique.
Then $H$ is $(m+1)$-connected. If a set of at most $m$ vertices disconnected $H$, some remaining
component would lie inside $F$, since the surviving vertices of $T$ form a clique. By \eqref{eq:3.1} that
component would be all of $F$, forcing the deleted set to be $T$. But $H-T=G[F]$ is connected.

Fix $e=uv$ with $u\in F$ and $v\in F\cup T$, and write $X=X_e$, $r=|X|-m$. List all components
of $G-e-X$ as $D_1,...,D_t$, where $u\in D_1$ and $v\in D_2$. Both $D_1,D_2$ are odd. Put
\[
  \begin{gathered}p=|X\cap F|,\quad q=|X\cap O|,\quad d=|T\setminus X|,\\ F_i=F\cap D_i,\quad O_i=O\cap D_i,\quad t_i=|T\cap D_i|.\end{gathered}
\]
Let $a,b,h$ count the odd components contained in $F$, contained in $O$, and meeting $T$, respectively. Then
\begin{equation}\label{eq:3.2}
  p+q=d+r,\qquad \sum_i t_i=d,\qquad h=r+2-a-b\le d.
\end{equation}
Two useful bounds are
\begin{equation}\label{eq:3.3}
  t_i\ge d-q\quad(O_i\ne\emptyset),\qquad t_1\ge d-p\quad(p>0).
\end{equation}
For the first, $N_G(O_i)$ separates $O_i$ from $F$ and is contained in $(X\cap O)\cup (X\cap T)\cup (D_i\cap T)$.
For the second, $F_1$ is a nonempty proper subset of $F$, and its neighbours lie in $(X\cap F)\cup(X\cap T)\cup (D_1\cap T)\cup \{v\}$. Use \eqref{eq:3.1} and $|X\cap T|=m-d$.

\begin{lemma}\label{th:3.1}
If $p,q>0$, then either $a=b=0$ or
\[
  a=0,\qquad b=1,\qquad q=d,\qquad p=r.
\]
\end{lemma}
\begin{proof}
We first show that
\begin{equation}\label{eq:3.4}
  a>0\implies p\ge d+a,\qquad b>0\implies q\ge d+b\ \text{or}\ (q=d,\ b=1).
\end{equation}
If $a>0$, an odd component contained in $F$ is a proper subset of $F$ and has at most $p+m-d+1$
neighbours in $G$, allowing for $e$. Thus $p\ge d$ by \eqref{eq:3.1}. Restore $X\cap O$, leaving the proper
subset $X'=X\setminus O$ of $X$. The $a$ components persist. If $p>d$, then $|X'|=m+p-d>m$, so
$X'$ contains a matchable $m$-set by Lemma~\ref{th:2.1}. The minimality in \eqref{eq:2.1} yields $a\le \odd(G-e-X')\le p-d$.

If $p=d$, the same argument gives a contradiction unless $X'$ is exceptional. In that event
$G-X'$ has two factor-critical components. A factor-critical graph has no bridge, since deleting
the end of a bridge on its even side would leave the odd side unmatched. Consequently
deleting $e$ does not change the components of $G-X'$. One of them is properly contained in
$F$, contrary to the choice of $(T,F)$.

If $b>0$, then $q\ge d$ by \eqref{eq:3.3}. Restore $X\cap F$. The $b$ components persist, and if $q>d$
the same minimality argument gives $b\le q-d$. For $q=d$ the remaining $m$-set must be
exceptional. Of the two components left after deleting it and $e$, one contains $u\in F$. Thus
$b=1$, proving \eqref{eq:3.4}.

If $a,b>0$, then $p+q\ge 2d+a+b-1=d+r+1+(d-h)$, contradicting \eqref{eq:3.2}. If $a>0$
and $b=0$, then $q\le r-a=h-2$. As $p\ge d+a>q$ and $|O|\ge f>p$, some $O_j$ is nonempty.
By \eqref{eq:3.3} at most $q$ vertices of $T\setminus X$ lie outside $D_j$, so $h\le q+1$, a contradiction. Thus $a=0$.
Similarly at most $p$ vertices of $T\setminus X$ lie outside $D_1$, giving $h\le p+1$. If $b>0$, this means
$q=d+r-p\le d+b-1$. Now \eqref{eq:3.4} forces $q=d$ and $b=1$.
\end{proof}

We next isolate the step that allows us to use the same forest criterion for internal edges
and for edges between $F$ and $T$.

\begin{lemma}\label{th:3.2}
Let $J\subseteq H$ consist of edges of $G$ incident with $F$, and suppose $d_H(z)\ge m+2$
for all $z\in V(J)$. For each edge $e$ of $J$ such that $H-e$ is $(m+1)$-connected, assume that
\begin{equation}\label{eq:3.5}
  q=0\quad\text{and}\quad\bigl(d>0\ \text{or}\ \odd(G-T)=0\bigr).
\end{equation}
Then $J$ is a forest.
\end{lemma}
\begin{proof}
For edges whose deletion destroys $(m+1)$-connectivity in $H$, use the zero-parameter
choice in Lemma~\ref{th:2.3}. For any other edge let $Z_e=X=X_e\subseteq F\cup T$. We claim that $X$ contains
no exceptional $m$-set $S$. Indeed, by Lemma~\ref{th:2.1}, $G-S$ would have two odd components. If
$S=T$, this violates \eqref{eq:3.5}. Otherwise $T\setminus S\ne \emptyset$ and $F\cap S\ne \emptyset$. Every component of $G[O]$ has
neighbourhood $T$, so $O\cup (T\setminus S)$ lies in a single component of $G-S$. The other component
lies in $F\setminus S$, contradicting the choice of $F$.

For every odd component $D_i$ of $G-e-X$, mark $D_i\setminus O$ in $H-e-X$. We verify that
these are distinct nonempty components and retain all their neighbours in $X$. If $d=0$, all
components in $O$ are even and the assertion is immediate. If $d>0$, all of $O\cup (T\setminus X)$ lies
in one component, since $e$ has no end in $O$. Removing $O$ leaves the part of this component
in $H-e-X$ connected, as each excursion through $O$ can be replaced by an edge of the
clique on $T\setminus X$. No other component meets this clique. A neighbour in $X$ reached through
a vertex of $O$ belongs to $T\cap X$, and hence is adjacent in $H$ to every vertex of $T\setminus X$. Thus
no neighbour in $X$ is lost. Completing $T$ cannot restore $e$, which has an end in $F$. The ends
of $e$ remain in distinct marked components.

Since $H-e$ is $(m+1)$-connected, $\rho_e=r>0$. Lemma~\ref{th:2.2} gives \eqref{eq:2.2} before the restriction, so
the required bound holds afterwards, regardless of parity. For two incident edges with positive
parameters, any $m$-set in the intersection would be matchable, contradicting Lemma~\ref{th:2.2}. This
proves \eqref{eq:2.3} and the result follows from Lemma~\ref{th:2.3}.
\end{proof}

\section{Edges inside the smallest component}

\begin{lemma}\label{th:4.1}
The edges of $G[F]$ can be partitioned into sets $E_1,E_2$ such that $E_1$ forms a forest.
If $E_2\ne \emptyset$, then $T$ is exceptional, $G[F]$ is factor-critical and $G[F]-e$ is not factor-critical
for every $e\in E_2$.
\end{lemma}
\begin{proof}
Consider an edge $e=uv$ of $G[F]$ with $H-e$ still $(m+1)$-connected. Then $(H-e)-T=G[F]-e$ is connected. As $X$ separates $u$ and $v$ in $G-e$, we have $p>0$. For $i=1,2$, the set
\[
  (X\cap F)\cup(X\cap T)\cup(D_i\cap T)
\]
contains $N_{H-e}(F_i)$ and avoids both ends of $e$. It therefore separates them in $H-e$, giving
\begin{equation}\label{eq:4.1}
  t_i\ge d-p+1\quad(i=1,2).
\end{equation}
Suppose $q>0$. Since $h-1\le d-t_1\le p-1$, we have $h\le p$. This excludes the second
outcome of Lemma~\ref{th:3.1}, in which $h=r+1=p+1$. Thus $a=b=0$. Outside any two distinct
components at least $r$ odd components meet $T$, so
\begin{equation}\label{eq:4.2}
  t_i+t_j\le d-r\quad(i\ne j).
\end{equation}
Taking $i=1,j=2$ and using \eqref{eq:4.1} yields $2(d-p+1)\le d-r$, or $q\le p-2$. As $p<f\le |O|$,
choose $j$ with $O_j\ne \emptyset$ and $i\in \{1,2\}\setminus \{j\}$. Then
\[
  t_i+t_j\ge(d-p+1)+(d-q)=d-r+1,
\]
by \eqref{eq:4.1} and \eqref{eq:3.3}, a contradiction. Thus $q=0$.

Let $E_2$ consist of the edges $e$ of $G[F]$ for which $H-e$ is $(m+1)$-connected, $d=0$ and
$\odd(G-T)>0$. Set $E_1=E(G[F])\setminus E_2$. Since $d_H(z)=d_G(z)$ for $z\in F$, Lemma~\ref{th:3.2} makes
$E_1$ a forest. For $e\in E_2$ the set $T$ is exceptional by $k$-extendability, so $G-T$ consists of the
two factor-critical components $G[F],G[O]$ by Lemma~\ref{th:2.1}. Now $U=X\cap F$ has size $p=r\ge 1$.
Exactly one of the $r+2$ odd components of $G-e-X$ lies in $O$. Hence
\[
  \odd(G[F]-e-U)=r+1.
\]
For any $z\in U$, the set $U\setminus \{z\}$ of size $r-1$ violates Tutte's condition in $G[F]-e-z$. Thus
$G[F]-e$ is not factor-critical.
\end{proof}

\begin{lemma}\label{th:4.2}
The set $T$ is exceptional and $G[F]$ has at least two vertices of degree at most
three.
\end{lemma}
\begin{proof}
Every vertex in $F$ has at most $m$ neighbours outside $F$, so $\delta (G[F])\ge 2$. Thus $E_2\ne \emptyset$
in Lemma~\ref{th:4.1}, and $T$ is exceptional. The graph $G[F]$ is factor-critical and has no bridge.

Suppose that at most one vertex of $G[F]$ has degree less than four. If $G[F]$ is $2$-connected,
let $B=G[F]$ and let $z$ be this vertex, or any vertex if there is none. Otherwise choose an
end block $B$ whose non-cut vertices all have degree at least four. This is possible since there
are at least two end blocks and their non-cut vertices are disjoint. Let $z$ be its unique cut
vertex of $G[F]$. In either case $B$ is $2$-connected and $d_B(v)\ge 4$ for $v\ne z$.

The block $B$ is factor-critical, and $B-e$ fails to be factor-critical for each $e\in E_2\cap E(B)$.
This is immediate if $B=G[F]$. Otherwise, suppose two graphs meet only at $z$ and their union
is factor-critical. Deleting $z$ gives a perfect matching on each side with $z$ removed. When a
different vertex is deleted on one side, the other side has an even number of vertices outside
$z$ and must match them internally. Thus both sides are factor-critical. Conversely, if both
sides are factor-critical, a perfect matching after a vertex deletion is obtained by omitting $z$
on the opposite side. If $z$ itself is deleted, omit it on both sides. Apply this equivalence to
$B$ and the rest of $G[F]$ with $z$ retained. If $B-e$ were factor-critical for $e\in E_2\cap E(B)$, so
would be $G[F]-e$, contrary to Lemma~\ref{th:4.1}.

Write $s=|V(B)|$. If $d_B(z)\ge 3$, the first application of Lemma~\ref{th:2.3} in Section 2 shows that
$E_2\cap E(B)$ forms a forest. Thus $|E(B)|\le 2(s-1)$. If $d_B(z)=2$, apply that assertion in $B$
only to edges avoiding $z$. Each class has at most $s-2$ edges on $V(B)\setminus \{z\}$, and adding the
two edges at $z$ gives the same bound. In both cases
\[
  4(s-1)\ge 2|E(B)|=\sum_{v\in V(B)}d_B(v)\ge4(s-1)+d_B(z)>4(s-1),
\]
a contradiction.
\end{proof}

\section{Edges across the cut}

By Lemmas~\ref{th:2.1} and~\ref{th:4.2}, $n=2m$ and $G-T$ consists of two factor-critical components on
$F$ and $O$, with $3\le f\le m/2$ and $f$ odd. The two components of $G[T]$ also have order at least
$f$, since $V(G)\setminus T$ is itself an $m$-cut. Every $z\in T$ therefore has at most $m-f-1$ neighbours
in $T$ and at most $f$ in $F$. Hence
\begin{equation}\label{eq:5.1}
  |N_G(z)\cap O|\ge3\quad(z\in T).
\end{equation}

\begin{lemma}\label{th:5.1}
Let $e=xy$ with $x\in F$ and $y\in T$. If
\begin{equation}\label{eq:5.2}
  \lambda=|T\setminus N_G(x)|\le1,\qquad |N_G(y)\cap F|\ge\lambda+3,
\end{equation}
then the minimum witness $X_e$ is disjoint from $O$.
\end{lemma}
\begin{proof}
Use the notation of Section 3, with $x\in D_1$ and $y\in D_2$. Since $y\notin X$, we have $d\ge 1$.
Also $p>0$, since otherwise $G[F]$ and another edge from $y$ to $F$ would connect the two ends
in $G-e-X$. Suppose $q>0$. All vertices in $T\setminus X$ except possibly $y$ and the nonneighbours
of $x$ belong to $D_1$, so
\begin{equation}\label{eq:5.3}
  d-t_1\le\lambda+1\le2.
\end{equation}
Whenever $i\ne 1$ and $F_i\ne \emptyset$, the set $F_i$ is a proper subset of $F$ with no endpoint of $e$ in it.
By \eqref{eq:3.1},
\begin{equation}\label{eq:5.4}
  t_i\ge d-p+1=q-r+1.
\end{equation}

\smallskip\noindent\textbf{Case 1.} $b=1$. By Lemma~\ref{th:3.1}, $a=0$, $p=r$, $q=d$, and $h=r+1$. Exactly $r$ odd components
other than $D_1$ meet $T$. Since $r\le d-t_1\le p=r$ by \eqref{eq:3.3}, each contains just one vertex of
$T$. In particular $t_2=1$. If $F_2\ne \emptyset$, then \eqref{eq:5.4} gives $t_2\ge d-r+1\ge 2$ because $d\ge h$. Thus
all neighbours of $y$ in $F$ belong to $\{x\}\cup (X\cap F)$. Their number is at most $1+r\le \lambda +2$
by \eqref{eq:5.3}, contrary to \eqref{eq:5.2}.

\smallskip\noindent\textbf{Case 2.} $a=b=0$. Every odd component meets $T$. In particular $t_1\ge 1$. The bound \eqref{eq:4.2}
holds again. By \eqref{eq:5.3}, for every $i\ne 1$ we have
\begin{equation}\label{eq:5.5}
  t_i\le d-t_1-r\le\lambda+1-r,
\end{equation}
since at least $r$ odd components other than $D_1,D_i$ meet $T$.

Suppose $F_i\ne \emptyset$ for some $i\ne 1$. Combining \eqref{eq:5.4} and \eqref{eq:5.5} gives $q\le \lambda \le 1$. Choose
$z\in D_1\cap T$. By \eqref{eq:5.1}, $z$ has a neighbour in $O\setminus X$, so $O_1\ne \emptyset$. It follows from \eqref{eq:3.3} and \eqref{eq:5.4}
that
\[
  t_1+t_i\ge(d-q)+(d-p+1)=d-r+1,
\]
contradicting \eqref{eq:4.2}. Thus $F_i=\emptyset$ for all $i\ne 1$. In particular $F_2=\emptyset$, so \eqref{eq:5.2} gives $p\ge \lambda +2$.
If $O_i\ne \emptyset$ for some $i\ne 1$, then $t_i\ge d-q=p-r\ge \lambda +2-r$, contradicting \eqref{eq:5.5}. Consequently
$D_i\subseteq T$ for all $i\ne 1$.

For $r\ge 1$, choose an odd component $D_j$ distinct from $D_1,D_2$. A vertex in $D_j$ has degree
at most $m+r+t_j-1\le m+\lambda$, since it is not incident with $e$. For $r=0$, the odd component
$D_2$ has at most two vertices, so $D_2=\{y\}$ and $d_G(y)\le |X|+1=m+1$. Both conclusions
contradict \eqref{eq:1.1}. This proves $q=0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:1.1}]
Choose distinct vertices $x,x'\in F$ of degree at most
three in $G[F]$ by Lemma~\ref{th:4.2}. Each misses at most one vertex of $T$ by \eqref{eq:1.1}. If $f=3$, every
vertex of $F$ is adjacent to all of $T$, and we may choose any distinct $y,y'\in T$.

If $f\ge 5$, let $s$ be the number of vertices in $T$ with at least four neighbours in $F$. Counting
edges between $F$ and $T$ gives
\[
  f(m-f+3)\le e_G(F,T)\le3(m-s)+fs.
\]
Since $f-3>0$, this gives $s\ge m-f\ge 5$. At most two of these $s$ vertices fail to be common
neighbours of $x$ and $x'$. Choose two common neighbours $y,y'$ among them.

In both cases each of the four edges of the cycle $xyx'y'x$ satisfies \eqref{eq:5.2}. For each edge, $q=0$
by Lemma~\ref{th:5.1} and $d>0$ because its end in $T$ avoids its witness. The vertices $x,x'$ retain
their degrees in $H$, and $y,y'$ each have degree at least $(m-1)+3=m+2$ there. Applying
Lemma~\ref{th:3.2} to this cycle gives a contradiction. Thus $\delta (G)\le m+1$, completing the proof.
\end{proof}

\appendix
\section{Proof of the forest criterion}

We give the comparison argument of Lu, Luo and Ma \cite[Section 3]{ref5} with a single count of
the unused terms in the two partitions.

\begin{proof}[Proof of Lemma~\ref{th:2.3}]
First suppose that $H-e$ is not $(\ell +1)$-connected. Take a set $X$ of at
most $\ell$ vertices disconnecting $H-e$. Then $H-X$ is connected and $e$ is a bridge of it. Hence
$|X|=\ell$, since for $|X|<\ell$ the graph $H-X$ would be $2$-connected. Each of the two components
of $H-e-X$ sees all of $X$. Indeed, if one missed $x\in X$, its external neighbourhood in $H$
would have at most $\ell$ vertices and separate it from $x$. This proves the assertion for $\rho_e=0$.

\smallskip\noindent\textbf{The comparison.} For consecutive edges $e=vu$ and $g=uw$, put $X=Z_e$, $Y=Z_g$, $r=\rho_e$,
$s=\rho_g$. Call all components of $H-e-X$ rows and all components of $H-g-Y$ columns,
including the unmarked ones. Let $A,B$ be the rows containing $u,v$ and $D,E$ the columns
containing $u,w$, respectively. We prove
\begin{equation}\label{eq:A.1}
  |E|+s<|A|+r.
\end{equation}
Put $Z=X\cap Y$, $c=\ell -|Z|$, $x_Q=|X\cap Q|$ for each column $Q$, and $y_R=|Y\cap R|$ for each
row $R$. Condition \eqref{eq:2.3} gives $c\ge 0$, and
\begin{equation}\label{eq:A.2}
  \sum_Q x_Q=r+c,\qquad\sum_R y_R=s+c,\qquad v\in D\cup Y,\quad w\in A\cup X.
\end{equation}
The last two inclusions follow from the edges $uv,uw$. Except for $e,g$, every edge leaving $R\cap Q$
ends in $S(R,Q)=Z\cup (X\cap Q)\cup (Y\cap R)$, since its other end belongs to both $R\cup X$ and
$Q\cup Y$. We obtain
\begin{equation}\label{eq:A.3}
  x_D+y_A\ge c,
\end{equation}
\begin{equation}\label{eq:A.4}
  x_Q+y_R\ge c+1\quad(R\ne A,\ Q\ne D,\ R\cap Q\ne\emptyset).
\end{equation}
If $A\cap D=\{u\}$, use $d_H(u)\ge \ell +2$ and allow for the two edges at $u$. Otherwise $S(A,D)\cup \{u\}$
separates $(A\cap D)\setminus \{u\}$ from $v$, proving \eqref{eq:A.3}. For \eqref{eq:A.4}, the intersection contains none of
$u,v,w$ by \eqref{eq:A.2}, so $S(R,Q)$ separates it from $u$.

\smallskip\noindent\textbf{Marked rows and columns.} Let $a$ count the marked rows $R\ne A$ with $R\cap Y=\emptyset$. Each such
row avoids $u,w$ and remains connected in $H-g-Y$, so it lies in a single column. Let $a_Q$
count those lying in $Q$. Define $b,b_R$ symmetrically for marked columns other than $D$ disjoint
from $X$. Every neighbour in $X\setminus Y$ of the union of the $a_Q$ rows lies in $Q$, since the edge to it
survives in $H-g-Y$. Subtracting $|Z|$ from the required neighbourhood bound, and using
symmetry, yields
\begin{equation}\label{eq:A.5}
  x_Q\ge c+\min\{r,a_Q\}\quad(a_Q>0),\qquad y_R\ge c+\min\{s,b_R\}\quad(b_R>0).
\end{equation}

If $a=r+1$, all counted rows lie in one column. Indeed, if they occupied at least two, each
$a_Q$ would be at most $r$, and summing \eqref{eq:A.5} would give $r+c\ge 2c+r+1$. The column must
be $D$, as the row $B$ is counted and $v\in D$. Thus $x_D=r+c$, so $X\setminus Y\subseteq D$ and $b=s+1$.
Conversely $b=s+1$ forces all counted columns into $A$, gives $Y\setminus X\subseteq A$ and implies $a=r+1$.
In either case $\{u\},E,Y\setminus X$ are disjoint subsets of $A$, giving $|A|\ge 1+|E|+s+c$ and
proving \eqref{eq:A.1}. If $c=0$, then \eqref{eq:2.3} implies $X\subseteq Y$ or $Y\subseteq X$, so one of these cases applies.

\smallskip\noindent\textbf{Counting the remaining intersections.} Now $c\ge 1$, $a\le r$ and $b\le s$. For $Q\ne D$ let $\epsilon_Q$ be
one if $Q$ is marked and meets $X$, and zero otherwise. For $R\ne A$ define $\eta_R$ using $Y$ in the
same way. Thus
\[
  \sum_{Q\ne D}\epsilon_Q=s+1-b,\qquad\sum_{R\ne A}\eta_R=r+1-a.
\]
We claim the following lower bounds.
\begin{equation}\label{eq:A.6}
  \begin{aligned}x_D+y_A&\ge c+a_D+b_A,\\x_Q&\ge a_Q+\epsilon_Q\qquad(Q\ne D),\\y_R&\ge b_R+\eta_R\qquad(R\ne A).\end{aligned}
\end{equation}
The first follows from \eqref{eq:A.3} if $a_D=b_A=0$, and from \eqref{eq:A.5} otherwise. For the second, if
$a_Q=0$ use the definition of $\epsilon_Q$. If $a_Q>0$, then \eqref{eq:A.5} gives $x_Q\ge c+a_Q$, exceeding the stated
lower bound by at least $c-1$. The third follows symmetrically.

The sum of all left sides of \eqref{eq:A.6} minus the sum of all right sides is
\[
  (r+c)+(s+c)-\bigl[c+a+b+(s+1-b)+(r+1-a)\bigr]=c-2.
\]
All the differences are nonnegative. Thus $c\ge 2$, and no one of them can reach $c-1$.
Consequently $a_Q=0$ for $Q\ne D$ and $b_R=0$ for $R\ne A$. For such $Q,R$ we have
\[
  x_Q+y_R\le c-2+\epsilon_Q+\eta_R\le c.
\]
By \eqref{eq:A.4} all these intersections $R\cap Q$ are empty. In particular $E\subseteq A\cup X$. At least $s-b$
columns other than $D,E$ meet $X$, and $b_A=b$. By \eqref{eq:A.2} and \eqref{eq:A.6},
\[
  x_E\le r+c-x_D-(s-b)\le r+y_A-s.
\]
Since $\{u\},A\cap E,A\cap Y$ are disjoint subsets of $A$,
\[
  |E|+s=|A\cap E|+x_E+s\le|A\cap E|+y_A+r\le |A|-1+r.
\]
This proves \eqref{eq:A.1}. Orient a putative cycle of $J$ cyclically. To each edge assign the order
of its marked component containing its head plus its parameter $\rho_e$. By \eqref{eq:A.1} these integers
decrease strictly around the cycle, which is impossible.
\end{proof}

\section*{Use of generative AI}

OpenAI's ChatGPT was used to develop the proof in the initial draft and to write, check
and revise the manuscript.

\end{document}